\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1.04in,top=1.07in,bottom=1.03in,headheight=16pt]{geometry}
\usepackage{xcolor,hyperref,fancyhdr,mathtools,booktabs}
\definecolor{ink}{RGB}{23,50,75}
\definecolor{accent}{RGB}{0,104,107}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={Paired widths at orders four times an odd integer}}
\allowdisplaybreaks[1]\widowpenalty=6000\clubpenalty=6000
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\J}{\mathbf J}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\LL}{\mathcal L}
\newcommand{\EE}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\calP}{\mathcal P}
\newcommand{\e}{\mathrm e}

\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{accent}\bfseries COMBINATORICS\quad / \quad RESEARCH NOTE
\hfill 28 DECEMBER 2026}\par
\vspace{7pt}\hrule\vspace{15pt}
\noindent{\LARGE\bfseries\color{ink} Paired widths at orders four times an odd integer}\par
\vspace{9pt}
\noindent\emph{Partial results on the Hadamard density problem. Draft for review.}
\par\medskip
\noindent
Let $D(X)$ count the orders of real Hadamard matrices up to $X$, and
write $H(v)$ for existence at order $v$. Every order greater than two is
a multiple of four. Young \cite{eight} proves that almost every multiple
of eight is an order. It follows that
\[
 D(X)=\frac{X}{8}+
 \#\{m\le X/4:m\text{ odd and } H(4m)\}+o(X).
\]
The sharp target is therefore $D(X)\sim X/4$. Any positive lower
proportion of successes among odd $m$ would already improve the lower
bound $1/8$.

\medskip
\noindent\textbf{Status.} The arguments here do not improve the
density bound. They separate two matrix problems from the arithmetic
that supplies their parameters. One of the constructions gives an
explicit Hadamard matrix of order $7924$ in the companion note
\cite{cert}.

\subsection*{\color{ink}Where the arguments reach}
\noindent\textbf{Adding widths \quad\textnormal{Sections 1--3.}}
For almost every odd $m$ we obtain a labelled weighing matrix
of order $4m$ with weight $2n$ and width $2r$, where $m=nr$ and
$r$ is prime (Theorem~\ref{main}). The change to Young's construction
is to use a sum of two squares in place of four and retain the
complementary pairs. The count combines Farrell's fourth moment
\cite{sixteen} with Young's averaging over prime divisors. The matrix
argument uses the stated results of Young's preprints.

\medskip
\noindent\textbf{Filling the labels \quad\textnormal{Sections 4--5.}}
Ordinary filling would require $H(2r)$, impossible for odd $r>1$.
Proposition~\ref{fill} gives exact compatibility equations for a
different fill using the retained pairs. Proposition~\ref{finiteprop}
rules out a universal assertion for this particular fill, by a finite
calculation at $n=r=3$.

\medskip
\noindent\textbf{Matching the omissions directly \quad\textnormal{Section 6.}}
A second approach uses one copy of each of Young's two matrices
and a variable prime gap $k=m-p$. Theorem~\ref{many} supplies many
arithmetically admissible gaps for almost every odd $m$.
Theorem~\ref{positivecandidate} realizes the smaller matrix and
part of the larger one for a positive proportion of odd $m$.
The latter result gives the required zeros, both Gram congruences
and some exact orthogonality relations. The remaining inner products
must vanish over the integers to obtain a Hadamard matrix.

\medskip
\noindent\textbf{The finite example.}
At $m=1981$ and $p=1973$ all the inner products vanish as required.
The separate proof in \cite{cert} uses neither an asymptotic result
nor the computer-assisted exclusion in Section~5.
\clearpage

\sect{What can be halved}

A weighing
matrix of weight $n$ is a square $0,\pm1$ matrix $W$ with $WW\tr=nI$.
Following Young, $R(t,b)$ means a weighing matrix of weight $t$ and order
$tb$ whose columns have $t$ labels, one nonzero of each label per row.
Each label occurs on $b$ columns.

Call a witness for $R(2n,b)$ \emph{paired} if it comes from a weighing
matrix $W$ of weight $n$ and order $2nb$ with $2n$ column labels.
Each row sees $n$ distinct labels and the rows can be matched with rows
seeing the complementary sets. Replacing each pair by its sum and difference
gives the witness. Each label occurs on $b$ columns already in $W$.
We retain $W$ and the matching.

\begin{theorem}\label{main}
Fix $0<\delta\le 1/10$ and $\varepsilon>0$. For all but
$O_{\delta,\varepsilon}(X(\log\log X)^{-1+\varepsilon})$ odd
$m\in[X,2X]$ there is a prime divisor
\[
 \exp((\log X)^{9/10})<r\le X^\delta,\qquad n=m/r,
\]
such that $R(2n,2r)$ has a paired witness. In fact $n\equiv-1\bmod M$
for the slowly growing dyadic $M$ in \eqref{powers}, and there is a
paired witness at width $2d'$ for some odd $d'\le r^{1/3}$.
\end{theorem}

The resulting order is $4m$. Ordinary filling needs $H(2r)$, which is
impossible here. A different split, $R(n,4r)$, fails because $W$ of odd
weight is invertible modulo two, whereas all the different label indicators
would map to the same all-ones vector. Compare the square-multiplier
obstruction of Farrell \cite{far}. Indeed, for any nontrivial ordinary
fill $tb=4m$ with $m$ odd and $t,b>1$, the weight must be even, so $b=2$
is the only possible Hadamard width. In that case $R(2m,2)$ is already
equivalent to $H(4m)$ by compressing or expanding consecutive column pairs.

\paragraph{A more general obstruction.}
In a Hadamard matrix of order $4m$ with $m$ odd, no nonempty proper even
subset of the columns has constant product across the rows. Normalize
the first row and column to $+1$ and write $B$ for the binary indicator
of the negative entries. Over $\mathbb F_2$ the lower right
$(4m-1)$-square block of $B\tr B$ is $I+J$, with $J$ all ones,
since distinct nonfirst columns have $m$ common negative entries.
Thus the kernel of $B$ is spanned by the first coordinate and the
all-ones vector. Its only even vectors are zero and the all-ones vector.
The property is invariant under normalization.

In particular, a proper block of $4r$ columns cannot have two nonempty
groups partitioning the rows with all cross inner products zero on the
block. Such pairs would have even Hamming distance on that block, forcing
the product to be constant. This rules out keeping separate direct summands
mutually orthogonal on each such block, even with more general fills.

\sect{The two-square change to the matrices}

We use Young's notation in \cite[\S\S2--7]{eight}. Take a common dyadic
packet order $B\ge8$ for lengths through $4X$ as there, and put
\begin{equation}\label{powers}
 g=16^{6B},\quad G=64g,\quad D=2gG,\quad M=Dg=(\log\log X)^{o(1)} .
\end{equation}

\begin{lemma}\label{matrix}
Use the hypotheses of the width theorem in \cite[\S2]{eight}.
Thus $L=De$ with $e$ odd, $w=QL\le4X$, $g\mid Q$, $u$ positive odd,
$n=w-u$, $v=L-u$, $p=w-2u-1$ prime,
$\min(u,v)\ge8gG^2$, $L\ge100(u+1)$, $L\ge u\log^3u$, and $u$ sufficiently large.
If $k=u+1=x^2+y^2$ for positive integers $x,y$, then there is a
paired witness for
\[
                      R(2n,2d'),\qquad d'\ \text{odd},\qquad
                      d'\ll B^2 L^{12}.
\]
\end{lemma}

\begin{proof}
Put $a=p+1$, so $w+a=2n$ and $a\equiv2\bmod4$.
Take symmetric weighing matrices $P_x,P_y$ of weights $x^2,y^2$ and odd orders
$b_x,b_y$ from Young's square lemma \cite[\S4]{eight}.
On $d=b_x b_y$ coordinates set
\[
 D_0=P_x\otimes I_{b_y},\qquad D_1=I_{b_x}\otimes P_y .
\]
These commute, are symmetric, and their squares sum to $kI$.
Here $d$ is odd and $d\ll L^2$.
For the symmetric Paley conference $C_p$ of order $a$ and skew signed
permutation $J$ of \cite[\S4]{eight}, set
\[
 U=C_p\otimes I_d,\qquad V=I_a\otimes D_0+J\otimes D_1,\qquad
 W_2=\begin{pmatrix}U&V\\V&-U\end{pmatrix}.
\]
The two terms of $V$ have disjoint supports. We have $VV\tr=kI$
and $UV\tr=VU$ by $C_pJ=-JC_p$. Thus $W_2$ has weight $p+k=n$
and order $2ad$. Take $d$ copies of Young's first matrix $W_1$ of order
$2w$. The initial total order is $2d(w+a)=4nd$.

Use the labelling in \cite[\S4]{eight} without the extra channel bit.
Explicitly, on a group of $2h$ positions $(s,\eta)$, where $\eta=0,1$
distinguishes the two ends of a $J$-pair, the channel $(z_x,z_y)$
assigns the label
\[
    \big((s+((z_x+z_y)\bmod b_*))\bmod h,\ \eta\big),
    \qquad b_*=\max(b_x,b_y)\le h .
\]
The first coordinate is read modulo $h$. The two terms of $V$ use
different tags and only one channel coordinate varies at a given tag.
The sparse labels are distinct. Each label now occurs on $2d$ columns.

The parity check is essential. Young's first contribution to the degree of
a pair of points used to have an even multiplicity. Now that $d$ is odd,
observe that the omission sets of the two rows over a fixed index of
$T$ coincide, because the local block is $T\otimes\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$.
The markers may differ, but the pair degree is summed over markers.
The transposed half works identically. The other contribution is even
by column orthogonality of $V$. Marker totals and point degrees still
vanish. The mixed counts agree because $|V|=|V|\tr$ and the omissions in
the two dense halves are transposes.

Consequently Young's differences and corrections in
\cite[\S\S5--6]{eight} apply unchanged. They use $O(dL^4)$ copies of width
$2b$, $b=8B\operatorname{lcm}(L/2,L/2-u)\ll BL^2$.
For the exceptional group the initial order is still divisible by four,
each label occurs in half the rows and the pair degrees are even.
The residual has norm $O(dBL^7)$, so \cite[\S7]{eight} uses
$O(dBL^{10})$ units of width $4B$. Both increments are divisible by four,
leaving a width congruent to $2\bmod4$ and bounded by
$O(dB^2L^{10})$. The corrections end in an actual matching.
\end{proof}

The congruence condition is real. With $8\mid w$ and $n\equiv3\bmod8$,
$k=w-n+1\equiv6\bmod8$ cannot be a sum of two squares.
More generally, if the small block $V$ of weight $k$ has order
$a$ times an odd integer, that order is $2\bmod4$ and $k$ must be a
sum of two squares. Indeed a weighing matrix of even order $c$
gives a rational isometry $I_c\simeq kI_c$. For $c\equiv2\bmod4$,
equality of Hasse invariants gives
$(k,k)_\ell^{\binom c2}=(k,-1)_\ell=1$ at every odd prime $\ell$.
At $\ell\equiv3\bmod4$ this means $v_\ell(k)$ is even, as required
by the two-square theorem (see \cite[Chs.~III--IV]{serre} for the
quadratic form facts). We arrange $n\equiv-1\bmod M$
by choosing the prime divisor after fixing $m\bmod M$.

For odd $n$ Young's cycle in \cite[\S7]{eight} supplies a paired witness
of width $B$ (one copy before the exchanges). If $d'B\le r$, choose
$0\le i<B/2$ with $id'\equiv r\bmod B/2$. Then $2r=2id'+jB$
for some $j\ge0$. Direct sums with the same labels preserve pairing.

\sect{A shifted prime with a two-square gap}

Write $\LL=\log X$, $\lambda(p)=\log p$ for primes and $\lambda=0$ elsewhere.
Let $R$ range over powers of two with $\exp(\LL^{9/10})\le R$ and
$2R\le X^\delta$. Set
\[
 N=N_R=X/R,\qquad Y=Y_R=R^{1/100},\qquad H=H_R=\lfloor Y/\LL^4\rfloor.
\]
In formulas involving two scales use the corresponding subscripts.
Let $\mathcal E$ be the primes in $(Y,2Y]$ and
$\rho=\sum_{\ell\in\mathcal E}1/\ell\asymp1/\log Y$.
Take a nonnegative smooth function $\psi$ supported inside $(1,2)$
with integral one. Define
\[
 c(j)=\frac{1}{Z_0^2}
       \sum_{\substack{x^2+y^2=j\\x,y\equiv1\bmod M/2}}
            \psi(x/\sqrt H)\psi(y/\sqrt H),\qquad
 Z_0=\sum_{x\equiv1\bmod M/2}\psi(x/\sqrt H).
\]
This is a probability distribution on $2H<j<8H$, $j\equiv2\bmod M$.
We have $Z_0\sim 2\sqrt H/M$ and
$\max c(j)\le H^{-1+o(1)}$ by the elementary bound
$r_2(j)\le4\tau(j)$ for representations by two squares.
For $n\equiv-1\bmod M$ put
\begin{align}
 F_R(n)&=\frac1{2\rho}\sum_j c(j)\lambda(n-j)
                \sum_{\ell\in\mathcal E}\one_{\ell\mid n+j-1},\label{F}\\
 f_R(n)&=\frac12\sum_j c(j)\lambda(n-j).\label{f}
\end{align}
If $N/2\le n\le2N$ and $F_R(n)>0$, take
$k=j$, $p=n-j$, $u=j-1$, $w=n+j-1$, $e=\ell$ and $L=D\ell$.
Then $M\ell\mid w$, $p=w-2u-1$, and all size conditions of
Lemma~\ref{matrix} hold. Indeed $L/u\gg D\LL^4$ and $H$ exceeds
every fixed power of $\LL$. In particular
$d'\ll B^2(2DY)^{12}\le R^{1/3}$ for large $X$.
We now count such certificates.

\subsection{Removing the divisor with a fourth moment}

\begin{lemma}\label{remove}
Uniformly in $R$, for any fixed $A>0$,
\[
 \sum_{\substack{N/2\le n\le2N\\ n\equiv-1\bmod M}}
                  |F_R(n)-f_R(n)|^2\ll_A N\LL^{-A}.
\]
\end{lemma}
\begin{proof}
We use the matrix fourth moment of Farrell \cite[\S2]{sixteen}
with the periodic averaging of Young \cite[\S9]{eight}.
Partition $n$ into blocks $z+[0,H)$ with $H\mid z$. Write $n=z+s$,
$p=z+t$, where $0\le s<H$ and $-8H\le t\le0$. We may discard
the residue restriction for this upper bound, using the same right sides
in \eqref{F}--\eqref{f} for all $n$. Put
\[
 \Delta_z(v)=\sum_{\ell\in\mathcal E}
        (\one_{\ell\mid z+v}-1/\ell),\qquad
 B_z(s,t)=c(s-t)\Delta_z(2s-t-1).
\]
The difference vector is $B_z(\lambda(z+t))_t/(2\rho)$.
Its squared norm is at most
$O(H\LL^2\rho^{-2})\operatorname{tr}((B_zB_z\tr)^2)^{1/2}$.

Expand the trace on the four corners of two rows and two columns.
For fixed corners average the four $\Delta$ factors over the consecutive
values of $z/H$ for the blocks meeting our range. Replacing each prime
tuple by its complete-period average costs altogether
$O(Y^8H/N)$ for these corners. Indeed there are $O(Y^4)$ tuples,
each period is $O(Y^4)$ since the primes exceed $H$, and each term is bounded.
A prime occurring just once gives zero by the Chinese remainder theorem.
If the four arguments $2s-t-1$ are distinct, they are distinct modulo every
$\ell\in\mathcal E$ for large $X$. For a prime occurring $h\ge2$ times
the centered expectation is then $(1-h)(-1/\ell)^h$, by expansion
and disjointness of the congruences. Thus the total for two pairs or
one quadruple is $O(Y^{-2})$. When arguments coincide, the complete
average is $O(1)$ by the fourth moment of a sum of independent centered
Bernoulli variables of total variance at most $\rho$.
There are $O(H^3)$ such corners because each coincidence imposes a
nontrivial linear equation in the four indices. Using the maximum bound on $c$,
\[
 \EE_z\operatorname{tr}((B_zB_z\tr)^2)
 \ll H^{o(1)}\big(H^{-1}+Y^{-2}+Y^8H/N\big).
\]
Cauchy--Schwarz over the blocks proves the lemma.
\end{proof}

\subsection{The model for the gap distribution}

Put $\e(t)=\exp(2\pi i t)$ and
$c_q(j)=\sum_{a\bmod q}^{*}\e(aj/q)$, where the star denotes reduced
residues. Write $\chi$ for the real nonprincipal character modulo four,
$\mu_0$ for the M\"obius function. Let $\omega$ be the smooth probability
density of $x^2+y^2$ when $x,y$ are independent with density $\psi$.
For a cutoff $Z=\LL^C$ define
\begin{equation}\label{model}
 c_*(j)=\frac{M}{H}\one_{j\equiv2\bmod M}\,\omega(j/H)
        \sum_{\substack{q\le Z\\q\ {\rm odd}}}\frac{\chi(q)}q c_q(j).
\end{equation}

\begin{lemma}\label{fourier}
For every fixed $A>0$, taking $C$ sufficiently large gives
\[
 \sup_{\alpha\in\mathbb R}
       \bigg|\sum_j(c(j)-c_*(j))\e(\alpha j)\bigg|\ll_A\LL^{-A}.
\]
\end{lemma}
\begin{proof}
By Dirichlet approximation choose a reduced $a/b$ with
$b\le H/\LL^C$ and $|\beta|=|\alpha-a/b|\le 2\LL^C/(bH)$,
also $|\beta|\le b^{-2}$. When $b>Z$ the usual quadratic
Weyl bound, uniformly in a linear phase, gives for an interval of
length at most $2\sqrt H$ a bound
\[
 O\big((H/b+(\sqrt H+b)\log(2b))^{1/2}\big)
\]
for the unnormalized sum. This follows by one differencing and
summing $\min(2\sqrt H,1/(2\|2h\alpha\|))$ for $1\le h\le2\sqrt H$,
grouping the $h$ in intervals of length $\max(1,\lfloor b/8\rfloor)$
on which the distinct frequencies are separated by $\gg1/b$.
Impose the progression by additive characters and use partial summation
for $\psi$. After division by $Z_0$ and squaring the result is
$O(M^2\LL^{1-C})$.

To compare with the model, expand the progression in \eqref{model}
by characters. The rational harmonics $h/M+v/q$ for $0\le h<M$,
$(v,q)=1$, $q$ odd, are distinct modulo one. Their denominators are
at most $MZ$, their coefficients have modulus $1/q$, and the total
absolute coefficient sum is at most $MZ$. At most one is within
$1/(3(MZ)^2)$ of $-\alpha$ modulo one. For a frequency $\gamma$ the
sum $H^{-1}\sum_j\omega(j/H)\e(\gamma j)$ is
$O_B((1+H\|\gamma\|)^{-B})$ for every fixed $B$, by summation by parts.
When $b>Z$ a harmonic of denominator $d\le\sqrt Z$ is distinct
from $-a/b$ and at distance at least $1/(2bd)\ge\sqrt Z/(2H)$
from $-\alpha$. A harmonic of larger denominator has coefficient
$\le M/\sqrt Z$. This handles the model when $b>Z$.

For $b\le Z$, write $b=b_2q$ with $b_2$ dyadic and $q$ odd.
Split $a/b$ modulo one as $a_2/b_2+a_o/q$ with the two fractions reduced.
Averaging $x,y$ in complete residue classes modulo $\operatorname{lcm}(b,M)$
in the sum defining $c$ gives the complete mean of $\e(a(x^2+y^2)/b)$
conditional on $x,y\equiv1\bmod M/2$, times
$\int\omega(t)\e(\beta H t)\,dt$, with error $O(\LL^{O_C(1)}/\sqrt H)$.
Indeed on each progression the scaled mesh is at most $bM/\sqrt H$
and the smooth integrand has derivatives $O(1+H|\beta|)$.
The odd factor of the mean is
\[
 \left(q^{-1}\sum_{v\bmod q}\e(a_o v^2/q)\right)^2
       =\chi(q)/q
\]
by the quadratic Gauss sum evaluation, with value one at $q=1$.
For the dyadic factor use
\[
 (1+(M/2)t)^2=1+M(t+(M/4)t^2).
\]
The polynomial $t+(M/4)t^2$ permutes residues modulo every power
of two, since subtracting two values gives their input difference
times an odd number. The factor is zero unless $b_2\mid M$,
and otherwise equals $\e(2a_2/b_2)$.
These are exactly the coefficients from \eqref{model} at $-a/b$.
All other harmonics have distance $\gg (MZ)^{-2}$ from $-\alpha$.
Approximating the smooth sum at the matching frequency by its integral
finishes the comparison.
\end{proof}

Let $f_R^*$ be \eqref{f} with $c_*$ in place of $c$.
By Parseval on $\mathbb Z$ applied to the prime sequence truncated to
$[N/3,3N]$, Lemma~\ref{fourier} gives, for any prescribed fixed $A$,
\begin{equation}\label{replace}
 \sum_{\substack{N/2\le n\le2N\\ n\equiv-1\bmod M}}
      |f_R(n)-f_R^*(n)|^2\ll_A N\LL^{-A}
\end{equation}
with $C$ sufficiently large in terms of $A$. In what follows take
$A=40$ in \eqref{replace} and fix that $C$ for all scales.

\subsection{Centering and bounds on multiples}

The correct center is
\[
 \mathfrak S_Z(n)=\sum_{\substack{q\le Z\\q\ {\rm odd}}}
                \frac{\chi(q)\mu_0(q)c_q(n)}{q\varphi(q)}.
\]
It is common to all factorizations $m=rn$ in our range, since $r>Z$
and $c_q(rn)=c_q(n)$. To verify this center, fix the residue
of $n$ modulo $Mq$ in a term of $f_R^*$. The primes $p=n-j$
are restricted to $p\equiv-3\bmod M$ and the weight contains
$c_q(n-p)$. Averaging over reduced classes $v\bmod q$ gives
\[
 \frac1{\varphi(q)}\sum_{v\bmod q}^{*} c_q(n-v)
        =\frac{\mu_0(q)c_q(n)}{\varphi(q)}.
\]
The factor $M/2$ cancels $\varphi(M)$. This will be used for
long averages of \emph{smoothed} short sums.

The infinite series has the absolutely convergent product for fixed $m$
\[
 \mathfrak S(m)=
 \prod_{\ell>2}\left(1-\frac{\chi(\ell)c_\ell(m)}{\ell(\ell-1)}\right)
 \gg \prod_{\substack{\ell\mid m\\\ell>2}} (1-1/\ell)
\]
over primes. Its reciprocal has bounded moments of every fixed order in
the mean over $m\le 2X$. Indeed expand
$\prod_{\ell\mid m}(1+O_j(1/\ell))$ with nonnegative upper bounds and
count multiples, giving a convergent product of $1+O_j(1/\ell^2)$.
Both $\mathfrak S_Z$ and $\mathfrak S$ have bounded second moments,
also on $m=dk$ with $d=1$ or a prime $>Z$ and $k$ in a dyadic range.
For the truncated series bound it in absolute value by
$O(\prod_{\ell\mid m}(1+1/\ell))$ using the full product of absolute
local terms. Finally
\begin{equation}\label{tail}
 \sum_{m\le 2X}|\mathfrak S(m)-\mathfrak S_Z(m)|
       \ll X\sum_{q>Z}\frac{\tau(q)}{q\varphi(q)}
       \ll X Z^{-1/2}
\end{equation}
since $|c_q(m)|\le\sum_{b\mid(q,m)} b$.

Write $g_R=f_R-\mathfrak S_Z$ and $g_R^*=f_R^*-\mathfrak S_Z$
on $n\equiv-1\bmod M$, extending both by zero elsewhere.

\begin{lemma}\label{multiples}
For $d=1$ or a prime $Z<d\le X^{1/10}$, $K\asymp X/(Rd)$,
\[
                  \sum_{K\le k\le2K}|g_R(dk)|^2\ll K .
\]
\end{lemma}
\begin{proof}
It remains to bound the second moment of $f_R$. Drop the progression
restriction in the nonnegative square and use the formula \eqref{f}.
The diagonal contributes $O(K\LL^2\max c(j))=o(K)$.
For $i\ne j$ in the support the two-linear-form upper sieve
\cite[Lemma 5.1]{positive} gives
\[
 \sum_{K\le k\le2K}\lambda(dk-i)\lambda(dk-j)
     \ll K\prod_{\substack{\ell\mid i-j\\\ell>2}}(1+4/\ell).
\]
Here $\log K\asymp\LL$ and the extra prime factor of $d$ costs at most
a constant. Expand the product over odd squarefree divisors $b$ of $i-j$
with coefficients $4^{\nu(b)}/b$, where $\nu$ counts distinct primes.
For $b\le H^{1/3}$ the probability under $c$ of any fixed class
$j\bmod b$ is $\ll2^{\nu(b)}/b$. Fix $x$, solve for $y\bmod b$
in at most $2^{\nu(b)}$ ways, and count in the progression
$y\equiv1\bmod M/2$ using $bM=o(\sqrt H)$.
The resulting sum is bounded by $\prod_{\ell>2}(1+8/\ell^2)$ up to
a constant. Larger $b$ contribute $O(H^{-1/3+o(1)})$ pointwise for
$i\ne j$ by the divisor bound. This proves the claim.
\end{proof}

\subsection{Separated prime divisors}

For odd $a$ let $\calP_R(a)$ denote primes in $(R,2R]$ congruent to
$a\bmod M$. We use Young's multiplicative averaging \cite[\S10]{eight}.
The new feature is that the model has several small moduli.

\begin{lemma}\label{separated}
If $S\ge R^{300}$, $s\in(S,2S]$, $K=X/(RS)$, then uniformly in $a$,
\[
 \sum_{K/4\le k\le2K}
 \left|\sum_{\substack{r\in\calP_R(a)\\ X\le rsk\le2X}}
                    g_S(rk)\right|^2\ll KR^2\LL^{-12}.
\]
\end{lemma}
\begin{proof}
We first replace $g_S$ by $g_S^*$. By Cauchy--Schwarz, the cost in
squared norm is at most $R$ times a sum of squared errors from
\eqref{replace} at scale $S$, with multiplicity at most $O(\LL)$
(the number of prime divisors of any integer in range). This gives
$O(KR^2\LL^{-39})$ since $N_S=RK$.

Fix an odd $q\le Z$ and fix the residues of $r,k\bmod Mq$.
Write $b$ for the resulting residue of $rk$ and assume $b\equiv-1\bmod M$.
With $H=H_S$, the term to average is $G(rk)$, where
\[
 G(x)=\one_{[X/s,2X/s]}(x)\frac{\chi(q)}q
 \left(\frac{M}{2H}\sum_{p\equiv-3\bmod M}
     \lambda(p)c_q(b-p)\omega((x-p)/H)
       -\frac{\mu_0(q)c_q(b)}{\varphi(q)}\right).
\]
The number of choices of terms and residues is bounded by a fixed
power of $\LL$. We show an arbitrary logarithmic saving for each.
For some fixed $F$ depending only on $C$,
\begin{align}
 \|G\|_\infty&\ll\LL^F,\qquad
 \operatorname{Var}_{\mathbb R}G\ll \LL^F N_S/H,\label{var}\\
 \sup_I\left|\int_I G(x)\,dx\right|&\ll_D N_S\LL^{-D}
                                  \quad(D>0)\label{primitive}
\end{align}
where $I$ runs over intervals. The first line follows by differentiation
apart from the two endpoints. In the second line integrate the bump
first, incurring $O(H\LL^F)$ from the ends. Siegel--Walfisz for
modulus $Mq\le\LL^{C+1}$ and the reduced-class identity above give
the second line. Every contributing prime exceeds $Mq$.

For clarity, for any fixed $D>0$, and any reduced class $a'\bmod Mq$,
the estimate used for the smaller primes is
\begin{equation}\label{twist}
 \sum_{\substack{R<r\le2R,\ r\ {\rm prime}\\ r\equiv a'\bmod Mq}}
     r^{i\tau}\ll_D R\LL^{-D}
 \quad(\LL^{D+12}\le|\tau|\le X^2).
\end{equation}
This is the proof of the prime-sum lemma in \cite[\S10]{eight} with
$Mq$ in place of $M$. Here are the details of uniformity.
For a character modulo $Mq$, use truncated Perron for
$-(L'/L)(z-i\tau)$ at half-integers $y\asymp R$ with
$\Re z=1+1/\log y$ and height $T=\LL^{D+10}$.
The truncation error is $O(y\LL^2/T)$ by summing with the bound
$\Lambda(l)\le\log l$ for the von Mangoldt function, splitting at
$y/2,2y$ and summing the harmonic series near $y$.
Khale's region \cite[Theorem 1.1]{khale} permits moving to
$\Re z=1-\eta$, $\eta=c\LL^{-2/3}(\log\LL)^{-1/3}$, since
$\log(Mq)\ll_C\log\LL$ and the heights have absolute value
between $|\tau|/2$ and $3X^2$. Taking $c$ small, disks of radius $5\eta$
centered at $1+2\eta$ at those heights are zero- and pole-free.
Polynomial growth of $L$, the Euler product at the centers,
Borel--Carath\'eodory on disks of radius $4\eta$ and Cauchy's estimate
give $L'/L\ll\LL/\eta\ll\LL^2$ on disks of radius $3\eta$.
The horizontal integrals are $O(y\LL^2/T)$ and the vertical integral
is $O(y^{1-\eta}\LL^2\log T)$, which suffices since
$\eta\log R\gg\LL^{7/30}(\log\LL)^{-1/3}$.
Average over characters, discard proper prime powers and use partial
summation to give \eqref{twist}.

Write $\widehat G(\tau)=\int G(x)x^{-i\tau}\,dx/x$ on $(0,\infty)$.
Equation \eqref{primitive} and partial integration save any log power
for $|\tau|\le\LL^{D+12}$ for fixed $D$.
On $|\tau|>X^2$, \eqref{var} gives
$|\widehat G(\tau)|\ll\LL^F N_S/(H|\tau|)$, with squared tail smaller
than any negative power of $\LL$. Its total squared integral is
$O(\LL^{2F})$ by Plancherel. Consequently
\[
 \int_0^\infty\left|\sum_{r} G(rx)\right|^2\frac{dx}{x}
 =\frac{1}{2\pi}\int_{\mathbb R}|\widehat G(\tau)|^2
                  \left|\sum_r r^{i\tau}\right|^2d\tau
 \ll_{A} R^2\LL^{-A}
\]
for arbitrary $A$, choosing $D$ large in \eqref{twist}. The sums here
are over the fixed smaller-prime class. To pass to integers, for each $r$
the sum over $k$ of $\int_k^{k+1}|G(rk)-G(rx)|^2dx$
is $O(\|G\|_\infty\operatorname{Var}G)$, also when restricted to a
class of $k$. Cauchy--Schwarz over $r$ costs
$O(R^2\LL^{2F} N_S/H)$, negligible compared with $KR^2\LL^{-A}$
since $H\gg R^3/\LL^4$. On the range in question $dx\ll K\,dx/x$.
Summing the log-power many terms and classes gives the lemma.
\end{proof}

\subsection{Conclusion of the counting argument}

Fix an odd residue $b\bmod M$, and take $a=-b$.
For $m\equiv b\bmod M$ and $r\in\calP_R(a)$ dividing $m$, we have
$m/r\equiv-1\bmod M$. Write
\[
 \mu=\sum_R\sum_{r\in\calP_R(a)}\frac1r
     =\frac{\tfrac1{10}\log\log X+O_\delta(1)}{\varphi(M)}
     =(\log\log X)^{1-o(1)}
\]
by Siegel--Walfisz and partial summation. For this fixed prime set
the number of its divisors of a random integer in $[X,2X]$ has mean
$\mu+o(1)$ and variance $O(\mu)$ by counting single and double
multiples, with $O(X^{2\delta})$ pairs. Thus the count is at least
$\mu/2$ except on $O(X/\mu)$ integers, before restricting $m\bmod M$.

As in \cite[\S11]{eight},
\begin{equation}\label{variance}
 \sum_{X\le m\le2X}
  \left|\sum_R\sum_{\substack{r\in\calP_R(a)\\r\mid m}}
                               g_R(m/r)\right|^2\ll X\mu.
\end{equation}
Indeed Lemma~\ref{multiples} gives the diagonal bound. For distinct
$r,s$ at scales $R\le S<R^{300}$, Cauchy--Schwarz and that lemma
with multipliers $s,r$ give $O(X/(rs))$ per pair. The sum of
reciprocals of primes from $R$ to $2R^{300}$ is bounded.
For $S\ge R^{300}$ and fixed $s$ write $m=rsk$ and retain the inner
sum over $r$ with its signs. Cauchy--Schwarz on $k$ and
Lemmas~\ref{multiples} and \ref{separated} give
$O(KR\LL^{-6})$ with $K=X/(RS)$. Summing over $s$ and the
$O(\LL^2)$ scale pairs proves \eqref{variance}.
Lemma~\ref{remove} and Cauchy--Schwarz also give
\[
 \sum_{\substack{X\le m\le 2X\\m\equiv b\bmod M}}
       \sum_R\sum_{\substack{r\in\calP_R(a)\\ r\mid m}}
       |F_R(m/r)-f_R(m/r)|\ll X\mu\LL^{-4}.
\]

Take $0<\varepsilon<1$ and $\eta_0=(\log\log X)^{-\varepsilon/8}$.
By \eqref{tail} and the reciprocal moment bound,
$\mathfrak S_Z(m)\ge\eta_0$ outside $O_\varepsilon(X(\log\log X)^{-2})$
integers, taking a sufficiently high fixed moment.
By \eqref{variance}, the sum of the $g_R$ has absolute value at most
$\eta_0\mu/8$ outside $O(X/(\eta_0^2\mu))$ integers.
The summed replacement error is at most $\eta_0\mu/8$ outside
$O(X\LL^{-4}/\eta_0)$ integers in the class.
On the remaining integers of that class with at least $\mu/2$ eligible
prime divisors, the sum of $F_R(m/r)$ is at least $\eta_0\mu/4$.
Summing exceptional counts over $O(M)$ choices of $b$ is harmless since
$M=(\log\log X)^{o(1)}$. Lemma~\ref{matrix} and the width addition
following it now prove Theorem~\ref{main}.

\sect{An exact filling problem on the retained pairs}

This section gives a sufficient condition for density $1/4$. Theorem~\ref{main}
supplies its input. It does not settle the compatibility condition below.
Keep the \emph{unpaired} matrix $W$ and write
\[
 W=[W_1\ \cdots\ W_{2n}],\qquad W_\alpha\in
       \{0,\pm1\}^{4nr\times 2r},
\]
grouping by labels. Write $T$ for a skew signed permutation of the rows
matching complementary patterns. Thus each matched pair has one free
orientation sign, and $T^2=-I$. Set
\[
 K_{\alpha\beta}=W_\alpha\tr T W_\beta,\quad
 K=W\tr T W,\quad K_{\alpha\alpha}=0,\quad K\tr K=n^2I.
\]
The diagonal blocks vanish since paired rows never see the same label.
For each label choose two sign matrices $U_\alpha,V_\alpha$ of order $2r$.
Set $G_\alpha=\binom{U_\alpha}{V_\alpha}$.

\begin{proposition}\label{fill}
The matrix formed from the block columns
\[
                 A_\alpha=W_\alpha U_\alpha+T W_\alpha V_\alpha
\]
is Hadamard if and only if
\begin{align}
  G_\alpha\tr G_\alpha&=4rI \qquad(1\le\alpha\le 2n),\label{local}\\
 U_\alpha\tr K_{\alpha\beta} V_\beta
      &=V_\alpha\tr K_{\alpha\beta} U_\beta
                 \qquad(\alpha\ne\beta).\label{global}
\end{align}
\end{proposition}
\begin{proof}
In any row and at each label exactly one of the two summands contributes
a signed row. The diagonal Gram block is $nG_\alpha\tr G_\alpha$ and the
off-diagonal block is the difference in \eqref{global}, since
$W_\alpha\tr W_\beta=0$ for distinct labels and $T\tr=-T$.
\end{proof}

Condition \eqref{local} alone is available for all sufficiently large $r$
by the partial Hadamard results discussed in \cite{kline}, since one needs
only half of the columns at length $4r$. For fixed $G_\alpha$,
\eqref{global} is linear in $T$. Thus one may seek a signed perfect
matching, allowing all complementary pairs, subject to these linear
conditions. For a fixed matching without signs the variables are just
the orientation signs. Taking every $U_\alpha=V_\alpha$ would erase
\eqref{global} but would require $H(2r)$ in \eqref{local}.

\subsection{A test before searching for sign matrices}

There is a reverse test when the signed matching has been chosen.
Put $J_2=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
$F_{\alpha\beta}=J_2\otimes K_{\alpha\beta}$ and
\[
           P_\alpha=\frac{1}{4r}G_\alpha G_\alpha\tr,\qquad
           D_\alpha=2P_\alpha-I.
\]
Under \eqref{local}, $D_\alpha$ is a symmetric orthogonal involution
with zero diagonal, and $rD_\alpha$ is integral. In fact
\eqref{global} is then equivalent to the \emph{linear} test
\begin{equation}\label{linear}
          D_\alpha F_{\alpha\beta}+F_{\alpha\beta}D_\beta=0
                  \qquad\text{for all }\alpha,\beta .
\end{equation}
To see this, take $F$ with the displayed blocks. It is symmetric and
$F^2=n^2I$. If $P$ is the direct sum of the $P_\alpha$,
\eqref{global} says $PFP=0$. Since $P$ has half rank, $F$ exchanges
its image and kernel. This is equivalent to $(2P-I)F+F(2P-I)=0$.

\begin{proposition}\label{reject}
For $r>1$ there is no fill of this form if at even one label $\alpha$
the matrices
\[
                      K_{\alpha\beta}K_{\alpha\beta}\tr
                           \qquad(\beta\ne\alpha)
\]
have only scalar matrices in their common real commutant.
The same test works with all even closed products of the $K$-blocks
based at $\alpha$.
\end{proposition}
\begin{proof}
By \eqref{linear} the two-by-two array of $2r$-square blocks of
$D_\alpha$ commutes with $I_2$ tensored with each displayed product.
The same holds on following any even closed walk of labels, since
$J_2^2=-I_2$. If the commutant is scalar, symmetry, the zero diagonal
and orthogonality force
$D_\alpha=\left(\begin{smallmatrix}0&\pm I\\\pm I&0\end{smallmatrix}\right)$.
Its positive eigenspace contains $G_\alpha$, forcing
$V_\alpha=\pm U_\alpha$ and hence $H(2r)$, impossible.
\end{proof}

One possible objective in the corrections would be to preserve
a nontrivial system of invariant subspaces for the even closed products.
Passing this test alone is insufficient. One would need involutions
satisfying \eqref{linear} whose positive eigenspaces have orthogonal
sign bases. Equivalently, one could construct the sign bases first and
solve the constrained matching problem. Either would have to work for
enough of the factorizations in Theorem~\ref{main}. The finite test in Section~\ref{finite} shows that
one cannot assert this for every pair of odd parameters.

\subsection{A restriction on any weighing-matrix product}

A possible alternative to \eqref{global} is to multiply the paired
witness by an arbitrary weighing matrix of weight $2r$. There is a
restriction even if we abandon the labels for this multiplication.
Call a square matrix decomposable if independent row and column
permutations put it in two nonempty diagonal blocks.

\begin{proposition}\label{indecomp}
Suppose $n>r$ are odd and $H=AB$ is Hadamard of order $4nr$,
where $A,B$ are weighing matrices of weights $2n,2r$ respectively.
Then $A$ is indecomposable.
\end{proposition}
\begin{proof}
Otherwise take a diagonal block of $A$ of size $b\le 2nr$, and
write $H_0,B_0$ for the corresponding rows of $H,B$. Thus
$H_0\tr H_0=2n B_0\tr B_0$. Its diagonal shows that each column
of $B_0$ has weight $s=b/(2n)$, with $1\le s\le r$. Any one such
column meets at most $1+s(2r-1)$ columns, including itself.

Separate the columns of $H_0$ by their sign products.
If $s$ is odd, columns in the same class have inner product $2\bmod4$.
A column of the larger class must therefore meet at least $2nr$
columns in $B_0$. If $s$ is even, both classes occur by the constant
product obstruction of Section~1 applied to the transpose. Columns
in opposite classes have inner product $2\bmod4$, so a column of
the smaller class meets at least $2nr$ columns. Both conclusions
contradict $1+s(2r-1)<2nr$.
\end{proof}

In particular, when padding the width one cannot preserve the separate
summands through row pairing and then use a general weighing matrix
for the last factor. This does not exclude matchings between summands.

\sect{A finite obstruction for the skew signed matching}\label{finite}

\begin{proposition}[Computer-assisted]\label{finiteprop}
For $n=r=3$, there is no choice of $W$, labelling, complementary
matching, orientation signs and $G_\alpha$ in Proposition~\ref{fill}
that produces a Hadamard matrix.
\end{proposition}

This concerns only the proposed fill. Hadamard matrices of order $36$
exist. The small case tests whether pairing itself forces the
compatibility needed by this particular method.

\begin{proof}
Every weighing matrix of weight three is equivalent to a direct sum
of order-four conference matrices. Indeed, start from a row on columns
$a,b,c$. Every other row meeting it meets it in exactly two places,
and each of the three columns occurs twice more. Thus there is one row
each on $abx,acy,bcz$. Pairwise orthogonality forces $x=y=z$,
closing the four-by-four block. Order the columns as desired and put
the zeros on the diagonal. Sign changes normalize the first row and
column, after which the lower three-by-three part is a skew three-cycle
up to overall reversal. Both orientations are equivalent by sign
changes, with no further column permutation needed. We use
\[
 \begin{pmatrix}
 0&1&1&1\\-1&0&1&-1\\-1&-1&0&1\\-1&1&-1&0
 \end{pmatrix}.
\]
Indeed for $W\mapsto RWS$ with signed permutations $R,S$, conjugate
$T$ by $R$ and compensate the column change by $S\tr$ in the local
row coordinates of both $U,V$, transporting the labels. Existence
of a fill is invariant.

Every pair of columns in one block meets, so its four labels must
be distinct. Specify each of the nine blocks by the pair of omitted
labels. Each label occurs six times and hence is omitted three times.
The nine pairs are precisely the data of a loopless cubic multigraph
on six vertices. Generating nondecreasing edge lists subject to the
degrees gives $760$ labelled graphs and nine types modulo all $6!$
permutations of the labels.

For each type the program lists all bijections between complementary
row patterns, retaining one matching under permutations of repeated
blocks. In the graph on the nine blocks whose edges are matched rows,
switching the signs of all rows and columns of one block preserves $W$
and changes the signs on its incident edges. We can therefore fix all
orientation signs on a spanning forest. Enumerate every remaining
sign. The resulting case counts are as follows.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Omitted pairs & Unsigned & Signed & Remaining\\ \midrule
\texttt{01 01 01 23 23 23 45 45 45} & 251 & 275456 & 0\\
\texttt{01 01 01 23 23 24 35 45 45} & 224 & 254976 & 0\\
\texttt{01 01 01 23 24 25 34 35 45} & 216 & 245760 & 0\\
\texttt{01 01 02 12 23 34 35 45 45} & 192 & 202752 & 0\\
\texttt{01 01 02 13 23 24 35 45 45} & 288 & 319488 & 0\\
\texttt{01 01 02 13 24 24 35 35 45} & 224 & 254976 & 0\\
\texttt{01 01 02 13 24 25 34 35 45} & 288 & 319488 & 0\\
\texttt{01 02 03 12 14 25 34 35 45} & 384 & 423936 & 0\\
\texttt{01 02 03 14 15 24 25 34 35} & 512 & 573440 & 0\\
\bottomrule
\end{tabular}
\end{center}

Here is the rejection test. At label $i$ write
\[
            3D_i=\begin{pmatrix}A_i&B_i\\B_i\tr&C_i\end{pmatrix}.
\]
Off the diagonal its entries are half the inner products of sign
rows of length six, so they belong to $[-3,3]\cap\mathbb Z$ and
are odd exactly for equal row products. Each row has squared norm nine
and the diagonal is zero. In particular $A_i$ cannot vanish, since
among six rows two have the same product. In the whole matrix each
of the two product classes has size $h\equiv2\bmod4$, by summing the
squares in a row of that class, giving $h-1\equiv9\bmod4$.
A single class of size twelve is thus impossible.

For $A_i$ impose commutation with the even closed products of lengths
two and four, as in Proposition~\ref{reject}. This is a linear system
in fifteen variables. Reduce modulo seven. Full rank eliminates the
case, and for small nullity one can enumerate the nonzero solutions
and use the unique entrywise lift to $[-3,3]$. Retain only lifts
admitting the required parity classes and with squared row norms at
most nine. For all but the first graph in the table this rejects
every signed matching at some label.

For the first graph, $9200$ cases at label zero have a nonzero
nullspace and $4288$ survive the parity and norm bounds.
For each of these cases all the off-diagonal $K_{ij}$ have integer
inverses, checked by multiplication. From \eqref{linear} we need
\[
         A_i K_{ij}=-K_{ij}C_j,\qquad
         B_i K_{ij}=K_{ij}B_j\tr.
\]
Thus $A_0$ determines $C_j$ for $j\ne0$, then the other $A_i$ and
finally $C_0$. Check all ordered pairs. Enumerate $B_0$ row by row
with both alignments of the two product classes and require
\[
 A_0^2+B_0B_0\tr=C_0^2+B_0\tr B_0=9I,\qquad A_0B_0+B_0C_0=0.
\]
For a closed product $L$ at zero of length two or three also impose
$B_0L=LB_0$ or $B_0L=LB_0\tr$, respectively. These follow by
\eqref{linear} along the walk. Propagate $B_0$ to the other $B_i$
and check the displayed transport equations for every ordered pair.
No candidate survives. The computation uses only necessary conditions,
so no search for sign bases is required.

The self-contained source \texttt{check36.cpp} uses integer arithmetic
and assertions. Compile with
\texttt{c++ -O3 -std=c++17 check36.cpp -o check36} and run
\texttt{./check36}. It reports $2\,870\,272$ signed cases in total.
\end{proof}

\sect{A direct route with a variable gap}\label{direct}

Here the aim is to avoid the extra width altogether. We seek a pairing at width two
from the outset. For an odd target $m$ take
\[
       p=m-k\equiv1\bmod4,\qquad u=k-1,\qquad
       a=p+1=2b,\qquad w=m+u=a+2u.
\]
Assume $p$ is prime and $2\le k\le a$. In particular $b$ is odd.
The matching lemma in \cite[Lemma~1]{cert} asks for two ingredients.

\begin{enumerate}
\item A symmetric conference matrix $C$ of order $a$ and two
weighing matrices $V,V'$ of order $a$, weight $k$, with
$C(V')\tr=VC$ and $|V'|=|V|\tr$. Write $Z_A=|V'|$.
\item A weighing matrix $P$ of order $w$, weight $m-1$, with
zero indicator $Z_A\oplus Z_E$. Here $Z_E$ has order $2u$ and
ones on its diagonal. The rows of $\J_{2u}-Z_E+I$ must match
the complements of the rows of its transpose.
\end{enumerate}
For instance $Z_E=(I+Q)\otimes\J_2$ works for this last matching
condition for any regular tournament $Q$ on $u$ vertices. Match the
two tags at each vertex. Each row sees its own tag and both tags at
each incoming neighbour. Its partner sees the opposite tag and both
tags at each outgoing neighbour.

Indeed the direct sum of
\[
 \begin{pmatrix}P&I\\I&-P\tr\end{pmatrix},\qquad
 \begin{pmatrix}C&V\\ V'&-C\end{pmatrix}
\]
has weight $m$ and order $4m$. Label the first halves by $A\cup E$
and $A$ and the second halves by $A'\cup E$ and $A'$, respectively.
The $Z_A$ condition pairs all rows indexed by $A$ with the opposite
halves of the other matrix. The $Z_E$ condition handles the rest.
This gives the paired witness for $R(2m,2)$ and hence $H(4m)$.

The fixed choice $k=8$ gives $H(7924)$ in \cite{cert}. More generally
no finite list of $k$ can yield positive density by this rule with
$p$ prime, since each shift of the primes has density zero.
We give an arithmetic estimate for varying $k$, a construction for
the first ingredient, and a restriction on the second.

\subsection{How often are there suitable arithmetic candidates?}

\begin{theorem}\label{many}
Fix $0<\gamma_1<\gamma_2<1/2$ and $A,B>0$.
For any odd squarefree $d_0\le(\log X)^B$, outside
$O_{A,B,\gamma_1,\gamma_2}(X(\log X)^{-A})$ odd $m\in[X,2X]$
there are at least
\[
       \gg_{B,\gamma_1,\gamma_2}
       \frac{X}{(d_0\varphi(d_0))^2(\log X)^3(\log\log X)^2}
\]
distinct integers $k\in(\gamma_1 X,\gamma_2 X)$ with $k$ a sum
of two squares and $p=m-k$ prime, $p\equiv1\bmod4$,
$d_0\mid (p+1)/2$. One may require $k\equiv 8\bmod32$ when
$m\equiv1\bmod4$, and $k\equiv2\bmod8$ when $m\equiv3\bmod4$.
\end{theorem}

\begin{proof}
Use the gap model of Section~3 at a fixed positive fraction of $X$.
For $m\equiv1,3\bmod4$ put $d=2,1$ respectively. Take $M=8$
in the distribution $c$ of Section~3, with $x,y\equiv1\bmod4$,
and use $k=d^2(x^2+y^2)$. Choose $H\asymp X$ and the support of
$\psi$ in a small neighbourhood of an interior point of $(1,2)$
so that $d^2j$ is in the prescribed interval throughout the support.
This is possible by centering at any interior value of that interval.
Then $k\equiv2d^2\bmod 8d^2$, so $p$ is automatically $1\bmod4$.

Write $q_0=8d^2$ and let $\lambda_0(p)=\lambda(p)
\one_{p\equiv-1\bmod d_0}$. Consider
\[
            f(m)=\frac{\varphi(d_0)}2\sum_j c(j)\lambda_0(m-d^2j).
\]
Lemma~\ref{fourier} applies without change with $H\asymp X$ and
$M=8$. Dilating by $d^2$ just evaluates the Fourier sums at
$d^2\alpha$. Thus by Parseval we may replace $c$ by $c_*$ with
arbitrary log-power mean square saving, even after the prefactor.
Here and below the exponent $C$ in $Z=(\log X)^C$ may depend
on the savings and on $B$.

For each odd $q$ the resulting Ramanujan term is
$c_q((m-p)/d^2)=c_q(m-p)$ since $d$ is dyadic. Use
Siegel--Walfisz for the modulus $q_0\operatorname{lcm}(d_0,q)$
with the smooth weight
$(d^2H)^{-1}\omega((m-p)/(d^2H))$. The integral of this weight
is one and the contributing $p$ are comparable to $X$.
The factor $q_0\varphi(d_0)/2$ cancels the density of primes in the
two prescribed unit classes modulo $q_0$ and $d_0$. The total error
is smaller than any prescribed negative power of $\LL$ since the
moduli, number of terms and coefficients are all bounded by fixed
powers of $\LL$.

The main term is the sum for $q\le Z$ of $\chi(q)/q$ times the
mean of $c_q(m-p)$ over reduced residues with $p\equiv-1\bmod d_0$.
This mean is multiplicative in odd $q$. At primes $\ell\nmid d_0$
it is $-c_\ell(m)/(\ell-1)$ as before, and at $\ell\mid d_0$ it is
$c_\ell(m+1)$. At powers $\ell^j$ with $j\ge2$ it vanishes, since
the last base-$\ell$ digit of $p$ is unrestricted, even at primes
of $d_0$. The full main term is therefore
\[
 \mathfrak S^{(d_0)}(m)=
 \prod_{\substack{\ell>2\\\ell\nmid d_0}}
       \left(1-\frac{\chi(\ell)c_\ell(m)}{\ell(\ell-1)}\right)
 \prod_{\ell\mid d_0}
       \left(1+\frac{\chi(\ell)c_\ell(m+1)}{\ell}\right)
   \gg \frac{1}{d_0\log\log X}.
\]
The second product is at least $1/d_0$. For the first use the same
bound as for $\mathfrak S$ and the elementary Mertens lower bound for
$\varphi(m)/m$. The absolute tail beyond $Z$ has sum over $m$
at most $O(X\tau(d_0)(Z/d_0)^{-1/2})$ by \eqref{tail}, splitting
off the part of $q$ supported on $d_0$, whose coefficient has
modulus at most one. Taking $C$ large, Markov's inequality and the
mean square replacement show $f(m)\gg1/(d_0\log\log X)$ with
the claimed exceptional count.

Finally $\sum_j c(j)^2\ll (\log X)/X$. To see this, equal sums
of two squares yield $(x-z)(x+z)=(t-y)(t+y)$, with the four
factors $O(\sqrt X)$. Zero products cost $O(X)$. For nonzero
products take the absolute values of the first and third factors
in ratio $u:v$ in lowest terms. They are $hu,hv$ and the other
two absolute values are $lv,lu$, with $h,l\ll\sqrt X/\max(u,v)$.
Summing gives $O(X\log X)$ choices before normalization.
Cauchy--Schwarz on the contributing $j$, using $\lambda_0\ll\log X$,
gives the asserted lower bound on the number of distinct gaps.
\end{proof}

This count imposes only the arithmetic conditions. For example it
allows a prescribed small odd squarefree divisor of the orbit length
$b$. It does not produce a single signing of either matrix.

\subsection{Using a reflection to fill the small block}

In the ring $\mathbb R[z]/(z^b-1)$ write $f^*(z)=f(z^{-1})$.
Call two polynomials $f,g$ with ternary coefficient vectors of length
$b$ complementary of weight $k$ if $ff^*+gg^*=k$ in this ring.

\begin{proposition}\label{reflection}
For $p=2b-1$ prime, $b$ odd, a complementary pair of weight $k$
supplies the first ingredient in Section~\ref{direct}. If the two
supports are the same set $D\subset\mathbb Z/b$ with $D=-D$,
then $Z_A$ is, up to permutations, $D_b\otimes\J_2$, where
$(D_b)_{xy}=\one_{y-x\in D}$.
\end{proposition}
\begin{proof}
Use the Paley matrix on the projective line over $\mathbb F_p$
in \cite[\S4]{eight}. For representatives $v_i$ of the lines in
$\mathbb F_{p^2}$ let $C_{ij}=\chi_p(\det(v_i,v_j))$.
A linear map $L$ induces a signed permutation sending $e_i$ to
$\chi_p(c)e_j$ if $Lv_i=cv_j$, where $\chi_p$ is the quadratic
character. This is a representation, and conjugation of $C$ by the
permutation multiplies it by $\chi_p(\det L)$.

Use powers of a primitive field element $\theta$ as representatives.
Let $T$ come from multiplication by $\theta$ and $R$ from Frobenius.
Thus $T^{2b}=-I$, $T$ anticommutes with $C$, and $R^2=I$,
$RC=CR$ since the determinant of Frobenius is $-1$, a square.
Also $RTR=-T^{-1}$, as $\theta^p=\theta^{p+1}/\theta$ and
the norm is a nonsquare. Put $Y=-T^2$ and $J=TR$. Then
\[
 Y^b=I,\quad J^2=-I,\quad JYJ^{-1}=Y^{-1},\quad
 CY=YC,\quad CJ=-JC.
\]
There are two $Y$-cycles, the even and odd projective indices,
interchanged by $J$. Hence the two terms in each of
\[
 V=f(Y)+g(Y)J,\qquad V'=f(Y)\tr+g(Y)J
\]
are disjoint and ternary. The second term is skew. The mixed
products in $VV\tr$ cancel since $J f(Y)\tr=f(Y)J$, and likewise
for $V'$. The complementary-pair identity gives weight $k$.
The two conjugation signs with $C$ give $C(V')\tr=VC$, and
$|V'|=|V|\tr$ follows from disjointness. Index the cycles by
$Y^x e_0$ and $Y^x J e_0$, ignoring signs. The action of $J$
switches the cycles and negates the index. Reversing the index
on the second cycle therefore makes the common symmetric support
in all four blocks equal to $D_b$.
\end{proof}

\subsection{Why ordinary consecutive Golay supports fail}

The other ingredient imposes a restriction even before searching
for signs. All calculations in the next test are over $\mathbb F_2$.
For a set $D\subset\mathbb Z/b$ also write $D=\sum_{x\in D}z^x$.

\begin{proposition}\label{mask}
Suppose $w$ is divisible by four, $b$ odd, and the zero indicator
of a weighing matrix of order $w$ has a diagonal summand
$D_b\otimes\J_2$. Put $s=|D|$. Then there is $\pi$ supported
outside $D$ with
\begin{equation}\label{masktest}
             \pi D^*+\pi^*D=DD^*+(s\bmod2)
                   \qquad\bmod (z^b-1).
\end{equation}
In particular $D$ cannot be a nonempty interval of even length.
\end{proposition}
\begin{proof}
Use one row out of each pair in this summand. At point $i$ let
$\pi_i(j)$ be the parity of the number of negative signs in the
two columns of point $j$, with value zero on holes. Let $e_i$
be the parity on all outside columns. The outside entries are
all signs. For distinct $i,l$, half the number of common nonzeros is
\[
    (w-2b)/2+b-2s+|(i+D)\cap(l+D)| .
\]
Orthogonality says this is the number of disagreements on the common
support. Modulo two the latter is
\[
 e_i+e_l+\sum_{j\notin(i+D)\cup(l+D)}(\pi_i(j)+\pi_l(j)).
\]
Fix $l-i\ne0$ and sum over $i$. The $e$ terms cancel. Put
$\pi(x)=\sum_i\pi_i(i+x)$. Because $\pi$ vanishes on $D$,
the resulting left side from the internal signs is the coefficient
at $l-i$ of $\pi D^*+\pi^*D$. The right side is the coefficient
of $DD^*$ since $b$ is odd and $w/2$ even. The constant coefficient
on the left is zero. This proves \eqref{masktest}.

Translate an interval to $D=1+z+\cdots+z^{s-1}$ with $s$ even.
As $D^*=z^{1-s}D$, \eqref{masktest} implies $DF=0$ where
$F=\pi+z^{s-1}\pi^*+D$. Multiplying by $1+z$ shows that $F$
is periodic with period $\gcd(b,s)$. It equals one on the whole
interval, hence everywhere. But at the unique fixed point of
$x\mapsto s-1-x$ modulo $b$, the two $\pi$ terms cancel and $D$
is zero, a contradiction.
\end{proof}

For an ordinary binary Golay pair of even length $s\le b$, the support
can be translated to a symmetric interval modulo $b$.
Proposition~\ref{reflection} then produces the desired $V,V'$,
but Proposition~\ref{mask} rules out the associated $P$.
Even without assumptions on $V$, the case $u=3$, $k=4$ fails here.
The internal six-by-six submatrix of $P$ on $E$ has two signs
per row and column. Its different rows meet evenly since the outside
length $a$ is even. Its support therefore consists of three disjoint
two-by-two squares. Choosing one row per square would give three
mutually orthogonal sign rows on the outside length $a\equiv2\bmod4$,
which is impossible.

There are nonconsecutive supports passing \eqref{masktest}. For $3\mid b$,
$b\ge9$, take $D=\{\pm1,\pm2\}$ and the complementary pair
\[
   z^{-2}\big((1+z)+z^3(1-z)\big),\qquad
   z^{-2}\big((1+z)-z^3(1-z)\big).
\]
It has weight eight by squaring and adding. The periodic function $F$
equal to one on nonmultiples of three and zero elsewhere satisfies
$DF=0$ over $\mathbb F_2$, since $D$ has two points in each nonzero
class modulo three. Choose $\pi$ on one point of each opposite pair
where $F+D$ is one, giving $\pi+\pi^*=F+D$. Thus \eqref{masktest}
holds. That is only a necessary condition. The order-7924 example
uses a different nonconsecutive support, with an actual signing.

\subsection{A stronger test after taking sums and differences}

The preceding example suggests trying the same three residue classes
with a longer complementary pair. There are two different parity tests
for this strategy. To describe them, let $U$ be a zero-one matrix of
order $b+u$ with even row and column sum $t$. We seek a signing $P$
of $U\otimes\J_2$. Here a point is a group of two rows or two columns.

\begin{lemma}\label{mod4}
There is a signing with $PP\tr\equiv P\tr P\equiv0\bmod4$ if and
only if the two systems
\[
 \Pi U\tr+U\Pi\tr=UU\tr,\qquad
 \Lambda U+U\tr\Lambda\tr=U\tr U
\]
over $\mathbb F_2$ have solutions supported on $U$ and $U\tr$
respectively.
\end{lemma}
\begin{proof}
In each pair of rows choose the first. Write $\Pi_{ij}$ for the
parity of its negative signs in column pair $j$. Orthogonality modulo
four between two chosen rows says exactly that their number of
disagreements on common support has parity the number of common
column pairs. This is the first equation. Its diagonal holds because
$t$ is even. Using columns gives the second equation. Conversely,
at $U_{ij}=1$ use the block
\[
             \binom{1}{(-1)^{\Lambda_{ji}}}
                         \begin{pmatrix}1&(-1)^{\Pi_{ij}}\end{pmatrix}.
\]
Both rows of the block have parity $\Pi_{ij}$, and both columns
have parity $\Lambda_{ji}$. This checks all pairs in different
groups. The inner products in the same group are sums of $t$ terms
equal to $\pm2$ and hence divisible by four.
\end{proof}

Now restrict attention to signings in which each nonzero two-by-two
block has rank one. Write
\[
   \mathcal H=I_{b+u}\otimes\begin{pmatrix}1&1\\1&-1\end{pmatrix},
      \qquad T=\tfrac14\mathcal H P\mathcal H,\qquad M=|T|.
\]
At each nonzero point pair, $T$ has a single sign in one of four
positions. Call its row and column tags $\rho,\pi\in\{0,1\}$. In the
lemma they are $\Lambda_{ji},\Pi_{ij}$ respectively.
Conversely $P=\mathcal H T\mathcal H$ recovers a signing.
The target is now
\begin{equation}\label{targetT}
         TT\tr=T\tr T=(t/2)I,\qquad
         PP\tr=P\tr P=2tI ,
\end{equation}
where either pair of equalities implies the other. For $4\mid t$ a
necessary condition independent of the signs of $T$ is
\begin{equation}\label{testT}
                MM\tr=M\tr M=0\quad\text{over }\mathbb F_2 .
\end{equation}
This already implies both congruences of Lemma~\ref{mod4} by
$PP\tr=2\mathcal H TT\tr\mathcal H$ and its transpose counterpart.

\begin{proposition}\label{threefail}
Let $b=3c$ be odd and $D=\{3i\pm1:i\in I\}$ where $I=-I$ is
a consecutive interval of length $h$ in $\mathbb Z/c$ with $2\le h<c$
and $h$ a power of two. Suppose $U=\J_{b+u}-(D_b\oplus Z_0)$
has common sum $t$ divisible by four. Assume the four tag blocks
of $M$ on $A$-by-$A$ are circulant, and the two rectangles
between $A$ and $E$ use only tag zero at the $A$ end.
Then \eqref{testT} fails, whatever tags are used inside $E$.
\end{proposition}
\begin{proof}
Suppose \eqref{testT} holds. The mask test \eqref{masktest} applies
to $P$ since its proof uses only the congruences modulo four and
$w=2(b+u)$ is divisible by four, as $t=b+u-2h$ is even.
Let $\pi$ be the circulant profile of the column tag on $A$-by-$A$,
zero on holes. This is exactly the aggregate in that proof since
$b$ is odd. Hence $D(\pi+\pi^*+D)=0$ over $\mathbb F_2$.
The gcd of $D$ with $z^b-1$ is $z^3-1$, up to units. Indeed, up
to a monomial $D$ is $(1+z^2)(1+z^3)^{h-1}$, and $b$ is odd.
Thus $\pi+\pi^*+D$ has period three. It is symmetric, zero at
zero and one on $D$, hence indicates the nonmultiples of three.
The same holds for the row tag $\rho$ by transposition.

Evaluate the four circulants at a primitive cube root $\omega$
in $\mathbb F_4$ and call the resulting two-by-two matrix $L$.
The sum of all its entries is zero since $\J_b$ and $D$ both
vanish at $\omega$. Its tag-one row and column sums are nonzero,
since $\pi(\omega)+\pi(\omega)^2=1$ and likewise for $\rho$.
By \eqref{testT} the tag-one row is orthogonal to both rows under
the Hermitian form (transposition evaluates at $\omega^{-1}$).
Indeed this row has no entries on $E$. Thus $L$ has rank one.
An outer product with a nonzero row sum and a nonzero column sum
has nonzero total sum, a contradiction.
\end{proof}

The hypothesis on circulants matters here. The proposition rules out
changing just the overall signs in this class of blocks. It does not
rule out the entire zero pattern or a higher-rank block signing.

\clearpage
\subsection{An unbounded family passing the stronger test}

We next use seven instead of three residue classes. Two features of
the construction are useful. On the seven coordinates the incidence
matrix of a tournament gives the required products modulo two.
A separate regular matrix adjusts the integer weights on the two
tags without affecting those products.

\begin{theorem}\label{positivecandidate}
For $\gg X$ distinct odd $m\in[X,2X]$ there is a power of two
$X^{1/4}\le s\le X^{1/3}$ with $p=m-2s$ prime, $p\equiv1\bmod4$,
for which the following hold at $k=2s$.
\begin{enumerate}
\item The first ingredient of Section~\ref{direct} exists.
\item With that same $Z_A$ there is a signing $P$ with the prescribed
holes and matching on $E$, with all row and column weights $m-1$.
In the notation of \eqref{targetT}, $4\mid t$, every row and column
of $T$ has weight $t/2$, and \eqref{testT} holds. In particular
$PP\tr\equiv P\tr P\equiv(m-1)I\bmod4$.
\item The $2u$ rows on $E$ are mutually orthogonal over the integers.
At each point of $A$, the two rows are orthogonal and their difference
is orthogonal to every row on $E$. The same statements hold for columns.
Both off-diagonal tag blocks of $T$ on $A$-by-$A$ are nonempty.
\end{enumerate}
\end{theorem}

\begin{proof}
We give the parameters first, construct the ordinary part of $T$,
and then attach and sign the exceptional part. Take $s=2^j$ with
$12\mid j$ and $X\le p\le3X/2$ prime of the form
\begin{equation}\label{prog7}
 p=14c-1,\quad 39g\mid c,\quad g=127,\qquad
 c\equiv23\bmod32,\quad c\equiv2\bmod5,\quad c\equiv1\bmod7.
\end{equation}
These prescribe one reduced progression for $p$. Put $b=7c$,
$h=s/2$, $u=2s-1$, $e=c/39$, $m=p+2s$. Thus
\[
 t=b+s-1=8l,\qquad 4\cdot273\mid l,\qquad l/s^2\longrightarrow\infty .
\]
Indeed $b\equiv1\bmod32$ and $s\equiv1\bmod273$ since
$273=3\cdot7\cdot13$ divides $2^{12}-1$.

\paragraph{The small block and its support.}
Take an interval $I=-I$ of length $h$ in $\mathbb Z/(e/g)$.
A translation makes it symmetric since the modulus is odd.
Take a binary Golay pair $A,B$ on $I$. Starting at $(1,1)$,
the operation $(A,B)\mapsto(A+z^d B,A-z^d B)$ at length $d$
doubles both length and summed squared modulus. Translate both
words after reaching length $h$. Thus $AA^*+BB^*=2h$ modulo
$z^{e/g}-1$. Put
\[
 f=z^{-c} A(z^{273g})+z^c B(z^{273g}),\qquad
 g_1=z^{-c} A(z^{273g})-z^c B(z^{273g}).
\]
The combined weight is $4h=2s$. The common symmetric support is
$D=\{273g i\pm c:i\in I\}$ in $\mathbb Z/b$.
Proposition~\ref{reflection} gives the first ingredient with
$Z_A=D_b\otimes\J_2$. In the coordinates
$(i,r)\mapsto7i+cr$ on $\mathbb Z/c\times\mathbb Z/7$ this reads
\[
                  D_b=L\otimes\Delta ,
\]
where $L$ is the circulant on $39gI$ modulo $c$ and $\Delta$
that on $\{-1,1\}$ modulo seven. The coordinates are bijective
by $7\nmid c$.

\paragraph{The support on $E$.}
Take a regular tournament $Q$ with $Z_0=I_u+Q$ satisfying
$Z_0 Z_0\tr=Z_0\tr Z_0=(s/2)(I_u+\J_u)$.
To obtain it, double the skew conference $[0]$ repeatedly by
$C\mapsto\left(\begin{smallmatrix}C&C+I\\ C-I&-C\end{smallmatrix}\right)$
to order $2s$. Its first row off the diagonal is all $+1$.
Its core $K$ has zero row sums and $KK\tr=uI_u-\J_u$.
Now $Q=(\J_u-I_u+K)/2$ gives the formula.
Use $Z_E=Z_0\otimes\J_2$ and
\[
       U=\J_{b+u}-(D_b\oplus Z_0),\qquad U_E=\J_u-Z_0=Q\tr .
\]
This supplies the required matching and the common sum $t$. Write
$N=\J_b-D_b$ for the ordinary part of $U$.

\paragraph{Choosing both tags on $A$-by-$A$.}
Work over $\mathbb F_2$ for the support products. Let $F$ be the
circulant on $\{1,2,4\}$ modulo seven, $R=I_7+F$ and $H=F\Delta$.
The identities $F+F\tr=\J_7+I_7$ and $FF\tr=\J_7$ give
\[
 RR\tr=HH\tr=0,\qquad H+H\tr=\Delta .
\]
The profiles of $R,H,R+H$ are respectively
$\{0,1,2,4\},\{0,1,2,5\},\{4,5\}$. Thus
\[
                    Y=\J_c\otimes R+L\otimes H
\]
is supported on $N$ and has integer row and column sum $4c-2h$.
First choose both tags equal to $Y$ on the nonzero positions of $N$.
With all tag-zero coordinates first, the resulting block of $M$ is
\[
                 M_A^0=\begin{pmatrix}N+Y&0\\0&Y\end{pmatrix}.
\]
Its two Gram matrices are both $\operatorname{diag}(\J_b,0)$ over
$\mathbb F_2$. Indeed $L$ has even row and column sums, so the
cross terms with $\J_c$ vanish. We have $YY\tr=0$,
$NN\tr=\J_b+LL\tr\otimes\Delta^2$ and
$NY\tr+YN\tr=LL\tr\otimes\Delta^2$. The transpose calculation
is identical.

\paragraph{Balancing the tags.}
We must reduce the tag-one count in every row and column to $4l$.
At an ordered pair of $c$-coordinates $i,j$ outside $L$ the
seven-by-seven mask for tag one is $R$. Flipping the tag on this
whole square changes the count per row and per column from four to
three. The number of flips needed is
\[
        d=4c-2h-4l=(c-3s+1)/2,\qquad 20\mid d
\]
by \eqref{prog7} and $s\equiv1\bmod5$. We make different choices
for the two tags.

Write $i=\alpha+39v$ with $0\le\alpha<39$, $v\in\mathbb Z/e$.
Let $B_*$ be the order-39 zero-one matrix indicating the negative
entries in the core of a normalized Hadamard matrix of order 40.
One may double a Paley matrix of order 20. Thus $B_*$ has row and
column sum 20 and both Gram matrices vanish modulo two
(the off-diagonal intersections have size ten).

Let $R_1$ be a circulant of order $e$ on $d/20$ shifts, avoiding
$g I$ and all shifts $1,3\bmod g$, and including all shifts
$2\bmod g$. This is possible since $d/(20e)\to39/40$,
$h=o(e)$ and $1/g<39/40<1-2/g$.
Obtain $R_2$ by complementing the rectangle on rows
$v\equiv0,1\bmod g$ and columns $v'\equiv2,3\bmod g$.
The four subrectangles form a two-by-two identity of constant
blocks, so this preserves all row and column sums. Put
\[
                    W_1=B_*\otimes R_1,\qquad W_2=B_*\otimes R_2 .
\]
These are supported outside $L$, and have row and column sums $d$.
On the support of $N$ choose the row and column tags to be, respectively,
\[
              Y+W_1\otimes\J_7,\qquad Y+W_2\otimes\J_7.
\]
Thus there are $4l$ occurrences of row tag one at each row point
and $4l$ of column tag one at each column point. Also the two tags
differ on the indicated rectangle wherever the $B_*$ entry is one.
Each such square has both kinds of unequal tags.

\paragraph{Checking the ordinary support after the flips.}
Call the resulting support on the two tags $M_A$. Each of its four
blocks differs from the corresponding block of $M_A^0$ by a sum of
terms of the forms
\[
         W_1\otimes\J_7,\qquad
         (B_*\otimes C)\otimes D_7 ,
\]
where $C$ depends only on row and column residues modulo $g$,
and $D_7$ is a seven-by-seven matrix. Indeed flipping both tags
according to $W_1$ adds the first term to the two diagonal blocks.
Changing the column choice to $W_2$ affects just the four subrectangles
above, on each of which the old and new seven-by-seven masks are
constant wherever $B_*=1$.

All row and column products of the changes with one another vanish
over $\mathbb F_2$ because of $B_*$. All products with terms of
$M_A^0$ containing $\J_c$ vanish by the even degrees of $B_*$.
For products with $L\otimes\Delta$ or $L\otimes H$, the first
kind of change vanishes by the even sums of $\Delta,H$.
The second vanishes because $L$ sums $h$ translates preserving
$\alpha$ and $v\bmod g$, and $h$ is even. This proves
\begin{equation}\label{ordinarygram}
             M_A M_A\tr=M_A\tr M_A=\operatorname{diag}(\J_b,0)
                    \quad\text{over }\mathbb F_2 .
\end{equation}

\paragraph{Two binary kernels.}
We need three vectors in each of $\ker U_E$ and $\ker U_E\tr$
over $\mathbb F_2$ that together cover the $u$ coordinates, meaning
that at each coordinate some vector has a one.
Here are explicit choices. Use the order of the doubling above,
with upper indices $1,\ldots,s-1$ and lower indices $0,\ldots,s-1$.
Write $e_j$ for the coordinate vector in the relevant half.
For $\ker U_E$ use
\[
        (\one,e_0),\qquad (e_1,\one+e_1),\qquad (e_2,\one+e_2).
\]
These are in the row space of $Z_0$ since they are the lower row
at zero and the sums of the upper and lower rows at $1,2$ respectively.
Indeed $Z_0U_E\tr=0$ modulo two.

For $\ker U_E\tr$ start at $s=4$ with the first three columns of
$Z_0$. Directly from the doubling they cover all seven coordinates
and $U_E\tr Z_0=0$ modulo two. To go from $s/2$ to $s$, keep the
three previous vectors on the upper coordinates. Extend them on
the lower coordinates by $\one,0,0$ respectively.
To check this, $U_E\tr=Q$ has, modulo two, upper left and lower
left blocks $Q_{\rm old}$ and $\binom{\one\tr}{Q_{\rm old}}$.
Every vector in $\ker Q_{\rm old}$ has even sum, since the column
sums of $Q_{\rm old}$ are odd. Also $(0,\one)$ is in $\ker Q$ by
the same doubling formula. These facts prove the claim by induction.

\paragraph{Connecting the two parts.}
For each triple of kernel vectors let $v_j\in\mathbb F_2^3$ be its
three bits at coordinate $j$ of $E$. It is nonzero. Partition the
ordinary points into eight groups indexed by $x\in\mathbb F_2^3$,
of size $l$ for each $x\ne0$ and $l-s+1$ for $x=0$. Keep together
the $273$ points with fixed $v$ (all $\alpha$ and all seven coordinates).
Both sizes are divisible by $273$. Put all points with
$v\equiv0,1,2,3\bmod g$ into a single nonzero group, possible since
$4/g<1/8$ and $l/b\to1/8$.

Form $b$-by-$u$ matrices $B_1,B_2$ from the two triples in the
order given, with entry $x\cdot v_j$ at an ordinary point of group
$x$ and exceptional point $j$. Each column has $4l$ ones and
each row has even weight, since the matrices defining the kernels
have odd column sums. On $A$-by-$E$ use tag zero at the ordinary
end and $B_1$ at the exceptional end. On $E$-by-$A$ use $B_2\tr$
at the exceptional end and zero at the ordinary end. Inside $E$
use $U_E$ with both tags zero. Thus the complete support, with
tags ordered $A_0,A_1,E_0,E_1$, is
\[
 M=\begin{pmatrix}
 M_{00}&M_{01}&\J+B_1&B_1\\
 M_{10}&M_{11}&0&0\\
 \J+B_2\tr&0&U_E&0\\
 B_2\tr&0&0&0
 \end{pmatrix}\quad\text{over }\mathbb F_2,\qquad
 M_A=(M_{ij})_{0\le i,j\le1}.
\]
At each point the tag-one count is $4l$ and hence so is the
tag-zero count, on both rows and columns.

For the ordinary rows, the extra Gram contribution from $E$ cancels
\eqref{ordinarygram}, since the agreement of any two rows of $B_1$
has odd size. For the mixed products we have
\[
 M_{00} B_2=M_{10} B_2=0,\qquad
 M_{00}\one=\one,\quad M_{10}\one=0 .
\]
In fact on vectors constant at fixed $v$ all the changes described
above act as zero by the even degrees of $B_*$. In $M_A^0$, $Y$
and $L\otimes\Delta$ act as zero by even sums on the seven
coordinates. This leaves just $\J_b$, and the columns of $B_2$
are even. Finally $(\J+B_1)U_E\tr=\J$ by the first kernel and
the odd row sums of $U_E$. These identities give all mixed products
zero modulo two. The transposed argument uses $B_2 U_E=0$.
For the remaining Gram blocks we give exact signings.

\paragraph{Exact orthogonality on $E$.}
Give all entries of $T$ on the support of $U_E$ sign $+1$.
On $E$-by-$A$ assign the signs in each nonzero group by $u$
orthogonal sign rows of length $l$, one per point of $E$.
Use $u$ orthogonal rows of length $l/273$ and repeat each column
$273$ times, so the signs are constant at fixed $v$ in that group.
For the zero group use a $u$-by-$(l-s+1)$ sign matrix $R_*$ with
\[
        R_*R_*\tr+U_E U_E\tr=l I_u .
\]
Indeed $U_E U_E\tr=(s/2)I_u+(s/2-1)\J_u$.
Concatenate $s/2-1$ copies of the core of a normalized Hadamard
matrix of order $2s$ with $u$ orthogonal sign rows of length
$l-s^2+3s/2$. Each core contributes $2s I_u-\J_u$, giving the identity.

The two partial sign matrices used here exist by an elementary
length addition. In addition to order $2s$, use a Paley Hadamard
order $3^j+1$ with $j$ the least positive odd integer giving order
at least $u$. It is $O(s)$ and $4\bmod8$. The gcd of the two orders
is four, so every multiple of four exceeding their product is a
nonnegative combination of them. Both required lengths qualify
since $l/s^2\to\infty$. Take $u$ rows and concatenate.

For a given exceptional point its row tag on $E$-by-$A$ is
constant in each group. Thus two different exceptional points have
zero inner product between any two tags on each nonzero group,
and on the zero group together with the internal entries by the
identity for $R_*$. The two tags at one point have disjoint supports.
The same assignment on the transpose, using $B_1$ and $U_E\tr$,
handles the columns. These two sign choices are independent.
In particular this completes the proof of \eqref{testT}.

\paragraph{Mixed products involving differences.}
The support of $M_{10}$ lies in the changed rectangle. For a fixed
ordinary row and a fixed $v'$ and seven-coordinate of the column,
either there is no entry or there are exactly twenty entries,
one at each neighbour in $B_*$. Give ten each sign. On these
twenty columns every row of $T$ on $E$ is constant, by the choice
of group and the repetition of its sign columns. Hence the $A_1$
rows are orthogonal to all rows on $E$ over the integers.
Use the transposed rule on $M_{01}$ for the columns. The signs
on $M_{00},M_{11}$ can be arbitrary for the stated conclusions.

In $P=\mathcal H T\mathcal H$ a difference at an ordinary point
picks out twice the tag-one row followed by the column transform.
The two tags at the same point in $T$ have equal weight and disjoint
supports, so the two rows of $P$ there are orthogonal. The assertions
about $E$, mixed products, and columns follow in the same way.

\paragraph{Counting the targets.}

It remains to count distinct targets. Write $s=2^j$ and let
$R(m)$ count the representations above. There are $\asymp\log X$
eligible exponents. The prime number theorem
in the progression \eqref{prog7} gives $\sum R(m)\gg X$,
and all targets are in $[X,2X]$ for large $X$. We give the
short second moment argument of Romanoff type.
Writing $L_0=\lceil\log_2 X\rceil$, the diagonal
costs $O(X)$. For two exponents differing by $v>0$, the upper
sieve \cite[Lemma~5.1]{positive} bounds their contribution by
\[
             \ll\frac{X}{\log^2 X}
             \prod_{\ell\mid 2^v-1}(1+4/\ell)
\]
over primes $\ell$. The sum of the products for $v\le L_0$ is
$O(L_0)$. To see this, expand over squarefree $d$ and use that
$\operatorname{ord}_d(2)\mid v$ for every contributing odd $d>1$.
For orders in $[2^i,2^{i+1})$ all these $d$ divide
$N_i=\prod_{v\le2^{i+1}}(2^v-1)$. The total of the coefficients
$4^{\nu(d)}/d$ there is at most
$\prod_{\ell\mid N_i}(1+4/\ell)\ll(i+1)^4$ by Mertens,
since $\log N_i\ll4^i$. Multiplying by $L_0/2^i$ and summing proves
the bound, with the divisor one handled separately. There are at most
$2L_0$ ordered exponent pairs per difference, so
$\sum R(m)^2\ll X$. Cauchy--Schwarz gives the claim.
\end{proof}

What remains in \eqref{targetT} is exact orthogonality among different
ordinary points and between the ordinary sums and the exceptional
part. The freedom to set the two large diagonal tag blocks arbitrarily
in the proof is only for the partial conclusions. We have no theorem
lifting these support congruences to an exact weighing matrix. Even
an exact construction on this progression would leave other residue
classes to treat.

\subsection{A further concrete signing problem}

The order-seven action also gives a different gap. Suppose
$p=14d-1$ is prime with $d$ odd, and use $k=10$, $u=9$,
$m=14d+9$. For the signed shift $T$ above use
$X=T^{-2a/7}$, $J=T^{a/2}$ as in \cite{cert}. On each seven-cycle put
\[
  A=X+X^2+X^4,\quad L=I+X+\cdots+X^6,\quad B=2A-L .
\]
These matrices commute with one another, their transposes, $C$ and
$J$. Here $AA\tr=2I+L$, $BB\tr=8I-L$ and $AB\tr=BA\tr$.
Consequently $V=A+JB$ and $V'=A\tr+JB\tr$ supply the first
ingredient. If $D_7$ denotes the circulant on $\{1,2,4\}$, the
resulting $Z_A$ is, after reversing the cyclic coordinate if needed,
$d$ copies of
\[
          \begin{pmatrix}D_7&\J_7\\\J_7&D_7\end{pmatrix}.
\]
The second ingredient asks for a weighing matrix of order $14d+18$,
weight $14d+8$, with these zero blocks and one block
$(I+Q)\otimes\J_2$ for a regular tournament on nine points.
For instance one could try $Q$ circulant on $\{1,4,6,7\}$ modulo nine.
At $d=61$ and $67$ the primes are $853$ and $937$.
The corresponding signings would give $H(3452)$ and $H(3788)$ respectively.
These are reductions only. No such signings are asserted.

\clearpage
\sect{What remains to prove}

The two approaches have different quantifiers. The first needs a
successful choice of divisor for almost every odd target. The second
needs a successful choice of prime gap. In each case one successful
choice per target would suffice.

\paragraph{Using the width.}
For $m=nr$ in Theorem~\ref{main}, an exact solution of
\eqref{local} and \eqref{global} would give $H(4m)$ immediately.
The unresolved requirement is compatibility between distinct labels.
The involution equations \eqref{linear} give a way to reject a
proposed matching before looking for sign matrices. Solving those
linear equations alone does not provide the sign matrices.
Proposition~\ref{finiteprop} excludes the particular skew matching
fill at one pair of parameters. It gives no general nonexistence result
for $H(4m)$.

\paragraph{Using the gap.}
Theorem~\ref{many} counts gaps without imposing the two matrix
conditions. The more restrictive family in Theorem~\ref{positivecandidate}
does give the first matrix and a partial signing of the second.
In \eqref{targetT} the row equations still needed are the inner products
between different ordinary points and those of the ordinary tag-zero
rows with the exceptional rows. Solving all the row equations would
suffice, since $T$ is square. The proof does not show that the particular
partially prescribed signs can be retained in an exact solution.

\paragraph{Scope of the construction at $7924$.}
The instance $1981=1973+8$ illustrates exact matching with a different
support. It settles the finite existence question at that order.
With $k=8$ fixed and $p$ restricted to prime powers, the underlying
set of targets has density zero. This is why the variable gap is
essential to this version of the density argument.

\end{document}